\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}

\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Bulk eigenvalue asymptotics for dense Fisher--Hartwig Toeplitz matrices},
  pdfauthor={Yiheng Fang}
}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\wind}{wind}
\newcommand{\T}{\mathbb T}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}

\title{Bulk eigenvalue asymptotics for dense Fisher--Hartwig Toeplitz matrices}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
Locating individual eigenvalues of large non-Hermitian Toeplitz matrices with a power singularity requires control at the scale of the spacing between consecutive eigenvalues. We consider the Fisher--Hartwig symbol \(a(e^{i\theta})=(2-2\cos\theta)^\gamma e^{i\beta(\theta-\pi)}\) with fixed \(0<\gamma<-\beta<1\). For \(z_j=e^{-2\pi i j/n}\), we prove that the eigenvalues can be labeled so that \(\lambda_{j,n}=a(z_j)+z_j a'(z_j)((1+2\gamma)\log n+c(z_j))/n+O(n^{-1-\eta})\) for every \(0<\eta<\min(2\gamma,1)\), uniformly on each fixed bulk interval of indices. The phase \(c\) is given by an absolutely convergent series of Fourier coefficients of a logarithm of the divided-difference symbol. The indexed eigenvalues are eventually simple. The proof balances a moving pole against the branch-cut contribution to an inverse Toeplitz corner. These two contributions have comparable size on a logarithmically displaced arc. Uniform bounds on the Hankel tails give an additive error small enough to count one zero near each predicted spectral parameter.
\end{abstract}

\vspace{4pt}

\section{Introduction}\label{sec:intro}

Locating and counting individual eigenvalues of a dense non-Hermitian
Toeplitz matrix is difficult even when its limiting spectral curve is
known. A distribution theorem describes where a macroscopic fraction of
the eigenvalues accumulates. To distinguish consecutive eigenvalues in
the bulk, a location formula must resolve displacements at the scale
\(1/n\). For the Fisher--Hartwig family considered here, the leading
displacement from samples of the symbol has size \((\log n)/n\).
The order-\(1/n\) correction is therefore needed to locate eigenvalues
within a vanishing fraction of their bulk spacing.

For an integrable symbol \(h\) on \(\T\), write
\[
 h_k=\frac{1}{2\pi}\int_0^{2\pi}h(e^{i\theta})e^{-ik\theta}\,d\theta,
 \qquad T_n(h)=(h_{i-j})_{0\le i,j<n},
 \qquad D_n(h)=\det T_n(h).
\]
Fix \(0<\gamma<-\beta<1\) and set
\(q=2\gamma,\ p=1+q,\ u=\gamma+\beta,\ v=\gamma-\beta\).
Our symbol is
\[
 a(e^{i\theta})=(2-2\cos\theta)^\gamma e^{i\beta(\theta-\pi)}
 \quad (0<\theta<2\pi),\qquad a(1)=0 .
\]
On an annulus about \(\T\) cut along the positive real axis, it extends
as \(a(z)=(1-z)^u(1-z^{-1})^v\), with principal powers. Indeed, the
arguments of the two factors on the circle are \((\theta-\pi)/2\)
and \(-(\theta-\pi)/2\). The Fourier coefficient formula
\(a_k=(-1)^k\Gamma(p)/(\Gamma(1+u-k)\Gamma(1+v+k))\)
\cite[Eq.~(9)]{dgk2009} shows that the matrices are dense for
\(v\ne1\). At \(v=1\) the entries above the first superdiagonal
vanish.

For \(w=e^{i\theta}\ne1\), put \(b_w(z)=z(a(z)-a(w))/(z-w)\),
with removable value \(wa'(w)\) at \(z=w\). Let \(L_w\) be a continuous
logarithm of \(b_w\) on the circle. Its existence will be proved in
Section~\ref{sec:factor}. Define
\begin{equation}\label{eq:phase}
\begin{aligned}
 c(w)={}&\log\!\left(\frac{-\pi}{\Gamma(p)\sin(\pi u)}\right)
        +\gamma\log(2-2\cos\theta)+i\beta(\theta-\pi)\\
       &-i(\theta-2\pi)-\Log\!\bigl(-\beta+i\gamma\cot(\theta/2)\bigr)
        +2\sum_{k\ge1}(L_w)_{-k}(w^{-k}-1).
\end{aligned}
\end{equation}
Here \(\log\) on positive numbers is real, and \(\Log\) denotes the
principal logarithm. Since \(-1<u<0\), the first logarithm has positive
argument. The nonzero Fourier modes are independent of the choice of
\(L_w\). The series converges absolutely and locally uniformly on
\(0<\theta<2\pi\). Formula~\eqref{eq:phase} specifies a continuous
phase, including the integer choice of its imaginary part that fixes
the labeling below.

\begin{theorem}\label{thm:bulk}
For each fixed pair \(0<\gamma<-\beta<1\), there is a labeling
\((\lambda_{j,n})_{0\le j<n}\) of the eigenvalues of \(T_n(a)\),
counted with algebraic multiplicity for every \(n\ge1\). For every
\(0<\delta<1/2\) and \(0<\eta<\min(2\gamma,1)\), it satisfies
\begin{equation}\label{eq:asymptotic}
 \lambda_{j,n}=a(z_j)+
   \frac{z_j a'(z_j)}{n}\bigl(p\log n+c(z_j)\bigr)
   +O_{\gamma,\beta,\delta,\eta}(n^{-1-\eta}),
 \qquad z_j=e^{-2\pi i j/n},
\end{equation}
uniformly for integers \(\delta n\le j\le(1-\delta)n\).
For each such \(\delta\), these eigenvalues are simple for all sufficiently
large \(n\).
\end{theorem}

Dai, Geary, and Kadanoff identified the coefficient \(1+2\gamma\) of the
logarithmic displacement for this symbol \cite{dgk2009}.
Kadanoff then derived a formal solvability condition at the \(1/n\)
scale \cite[Eqs.~(23)--(25)]{kadanoff2010}. Section~\ref{sec:corner}
relates that condition to the finite inverse corner and resolves the
reciprocal in the printed convolution. Bogoya, B\"ottcher, and Grudsky
proved a uniform bulk expansion for a class of Hessenberg symbols that
contains the slice \(v=1\)
\cite[Theorem~1.3]{bbg2012}. Section~\ref{sec:hessenberg} recovers their
phase with compatible branches. Surveys describe this Hessenberg
theory and its place among individual-eigenvalue results
\cite[Section~4.1]{bbgm2017}
\cite{bbg2023,bottcher2026}. For a related real-valued power-singularity
problem, Bogoya and Grudsky establish bulk eigenvalue expansions by a
simple-loop analysis \cite{bg2023}.

The proof of Theorem~\ref{thm:bulk} estimates two contributions to a
Fourier coefficient, one from a pole approaching the circle and the
other from the singularity at \(1\). Section~\ref{sec:factor} gives the
uniform factorization needed for this estimate, and
Section~\ref{sec:coeff} computes both amplitudes.
Section~\ref{sec:corner} controls the finite-section error in the
logarithmic strip where the two terms have comparable magnitude.
Section~\ref{sec:roots} uses this additive estimate to count and label
individual eigenvalues.

\section{Methods for the uniform factorization}\label{sec:factor}

Fix a closed interval \(J\Subset(0,2\pi)\), and a slightly larger closed
interval \(J'\Subset(0,2\pi)\) containing \(J\) in its interior. For
\(\arg t\in J'\) and \(|\log|t||\) small, define \(b_t\) by replacing
\(w\) by \(t\) in the divided difference, and set
\[
 f_t(z)=(1-z/t)b_t(z)=-\frac{z(a(z)-a(t))}{t}.
\]
Arguments in the slit annulus are taken in \((0,2\pi)\).
On both banks, \(|a(z)|=|z-1|^q|z|^{-v}\), so \(a\) is continuous
at \(1\) with value zero. Its circle values are injective because the
nonzero polar angles decrease strictly over an interval of length
\(2\pi|\beta|<2\pi\). Differentiation gives
\begin{equation*}
 \frac{a'(t)}{a(t)}=\frac{u}{t-1}+\frac{v}{t(t-1)},\qquad
 \frac{wa'(w)}{a(w)}=\beta-i\gamma\cot(\theta/2)
 \quad(w=e^{i\theta}\ne1).
\end{equation*}
The divided difference extends holomorphically across \(z=t\) by
the power series of \(a\). Thus \(b_t(z)\ne0\) on the circle when
\(|t|=1\) and \(\arg t\in J'\), including at \(z=t\) and \(z=1\).
By compactness in the closed slit coordinates, after shrinking the
\(z\) and \(t\) neighborhoods we have uniform positive lower and finite
upper bounds on \(|b_t(z)|\) throughout a fixed closed slit annulus
\(r\le |z|\le R\), \(r<1<R\), with \(t\) uniformly separated from its
bounding circles.

To determine the winding, take \(t=e^h w\) with \(h>0\) small. Near the
angle of \(a(w)\), write \(R_a(\beta(\theta-\pi))=|a(e^{i\theta})|\).
The derivative at \(h=0\) of
\(\log |a(e^h w)|-\log R_a(\arg a(e^h w))\) is
\[
 \beta+\frac{\gamma^2\cot^2(\theta/2)}{\beta}<0.
\]
This follows from the logarithmic derivative above and
\(d\log R_a/d\varphi=\gamma\cot(\theta/2)/\beta\), with
\(\varphi=\beta(\theta-\pi)\). The sign holds uniformly on \(J'\).
The outward radial ray from \(a(t)\) meets the curve once, with
decreasing argument of the curve at the crossing. Equivalently the
curve \(a-a(t)\) crosses its branch ray once from above to below, so
a continuous argument has net change \(-2\pi\).
Since \(1-t/z=(z-t)/z\) also has winding \(-1\), we obtain
\(\wind b_t=0\). Nonvanishing extends this conclusion to the entire
parameter neighborhood.

The slit annulus is simply connected, so \(b_t\) has a holomorphic
logarithm \(L_t\) there. Its limiting values at \(1\) coincide by the
zero winding, giving a continuous logarithm on \(\T\).
Near \(1\), the logarithm on both banks can be written as
\[
 L_t(z)=\log\!\left(\frac{-a(t)z}{z-t}\right)+
             \log\!\left(1-\frac{a(z)}{a(t)}\right).
\]
The first branch is analytic across \(1\), and the second is taken by
its Taylor series at \(a(z)/a(t)=0\).
Locally in \(t\) the branches can be chosen by
\(L_t=L_{t_0}+\Log(b_t/b_{t_0})\), since the quotient is uniformly
close to \(1\) on the closed slit annulus. The displayed expression
shows that \(L_t\) and \(\partial_t L_t\) have jumps \(O(s^q)\)
at \(z=1\pm s\) as \(s\downarrow0\). The only source of these jumps
is the second logarithm, whose value and parameter derivative are
both \(O(s^q)\) there. Away from \(1\), each bank extends analytically
across its contour and local logarithm branches extend by nonvanishing.
A finite cover of the compact parameter neighborhood then gives
uniform bounds on the locally chosen logarithms and their derivatives
on these contours.

For \(k\ge1\), deformation of the Fourier contour for \(g_k\) to
\(|z|=R\) gives the integral on that counterclockwise circle plus the
upper-minus-lower bank integral from \(1\) to \(R\), weighted by
\(z^{-k-1}/(2\pi i)\), minus the sum of the residues of \(g(z)z^{-k-1}\)
between the circles. The upper bank is oriented from \(1\) to \(R\)
on the boundary of the slit region. For \(g_{-k}\), the inward
deformation gives the counterclockwise \(r\)-circle integral minus the
upper-minus-lower integral from \(r\) to \(1\), weighted by
\(z^{k-1}/(2\pi i)\), when there are no poles. These identities follow
from the residue theorem, with the endpoint indentations vanishing
by boundedness. For each fixed exterior \(t\) the initial contour
can approach the unit circle from below the modulus of \(t\).
The circle contributions decay geometrically for bounded \(g\).
A jump \(O(s^q)\) contributes \(O(k^{-p})\) because
\(\log(1+s)\ge C s\) on the outer cut and
\((1-s)^{k-1}\le e^{-(k-1)s}\) on the inner cut. In particular
\[
 (L_t)_{\pm k}=O(k^{-p}),\qquad
 \partial_t(L_t)_{\pm k}=O(k^{-p}),
\]
uniformly on the parameter neighborhood, with differentiation under
the integral justified by the local uniform bounds.

Define
\[
 B_t(z)=\exp\!\left(\sum_{k\ge1}(L_t)_{-k}z^{-k}\right)
 \quad (|z|\ge1),\qquad
 B_t^+(z)=\exp\!\left((L_t)_0+\sum_{k\ge1}(L_t)_k z^k\right)
 \quad (|z|\le1).
\]
By absolute convergence and uniqueness of Fourier coefficients,
\(b_t=B_tB_t^+\) on \(\T\). The factors and their reciprocals are
uniformly bounded on their respective closed domains and have
absolutely summable coefficients by the convolution exponential
series. The coefficient derivative bound gives local Lipschitz
continuity of \(B_t(z)\) in \(t\), uniformly for \(|z|\ge1\).
For exterior \(z_1,z_2\) including the boundary,
\[
 |z_1^{-k}-z_2^{-k}|\le \min\{2,k|z_1^{-1}-z_2^{-1}|\}.
\]
Since \(\sum_{k\ge1}k^{\xi-p}<\infty\) for \(0<\xi<\min(q,1)\),
this gives uniform H\"older continuity of order \(\xi\) in \(z\).
It also proves the asserted convergence and continuity
in~\eqref{eq:phase}.

The estimates and eigenvalue count below are proved
analytically.

\section{The pole and branch-cut contributions}\label{sec:coeff}

For exterior \(t\) in the parameter neighborhood, put
\[
 f_-=B_t,\qquad f_+=(1-z/t)B_t^+,\qquad U=f_-/f_+,\qquad V=f_+/f_- .
\]
The symbols and their reciprocals have absolutely summable
coefficients for each \(t\), using the geometric series for
\((1-z/t)^{-1}\).

\begin{lemma}\label{lem:coeff}
Uniformly for \(\arg t\in J'\) and \(1<|t|\) in the parameter
neighborhood, and for \(0<\eta<\min(q,1)\),
\begin{equation}\label{eq:coeff}
\begin{aligned}
 U_k&=A(t)t^{-k}+D(t)k^{-p}+O(k^{-p-\eta}),\qquad
 V_{-k}=O(k^{-p}) \quad (k\ge1),\\
 A(t)&=\frac{B_t(t)^2}{t a'(t)},\qquad
 D(t)=-\frac{t B_t(1)^2\Gamma(p)\sin(\pi u)}{\pi a(t)^2}.
\end{aligned}
\end{equation}
The amplitudes \(A,D\) extend to the circle arc, are bounded away
from zero, and are H\"older continuous up to the arc of every order
\(0<\xi<\min(q,1)\). On the arc they satisfy \(e^{c(w)}=-A(w)/D(w)\).
\end{lemma}

\begin{proof}
In the inner slit annulus,
\(V=(1-z/t)(B_t^+)^2/b_t\). Only \(1/b_t\) has a jump there,
of size \(O(s^q)\) near \(z=1-s\), since \(a(z)=O(s^q)\) and
\(b_t\) is bounded away from zero. The inward deformation gives
\(V_{-k}=O(k^{-p})\).

In the outer slit annulus \(U=B_t^2/f_t\), with its only pole at
\(z=t\), simple, of residue \(-B_t(t)^2/a'(t)\). On \(z=1+s\)
the jump of \(a\), upper value minus lower value, is
\(-2i\sin(\pi u)s^q(1+s)^{-v}\) because the upper argument of
\(1-z\) is \(-\pi\). On both banks,
\[
 U(z)=\frac{t B_t(z)^2}{z a(t)}
       \left(1+\frac{a(z)}{a(t)}+O(s^{2q})\right).
\]
Consequently the jump of \(U\) is
\(-2i\sin(\pi u)t B_t(1)^2 a(t)^{-2}s^q+O(s^{q+\eta})\),
by the H\"older estimate for \(B_t\).
For small fixed \(\varepsilon>0\) the integral of the leading power is
\[
 \int_0^\varepsilon s^q(1+s)^{-k-1}\,ds
   =\Gamma(p) k^{-p}+O(k^{-p-1}).
\]
Indeed \(x=\log(1+s)\) turns the integrand into
\((e^x-1)^q e^{-kx}\,dx\), and \((e^x-1)^q=x^q(1+O(x))\).
The \(O(s^{q+\eta})\) jump leads to \(O(k^{-p-\eta})\).
The outer circle and the cut away from \(1\) give geometrically small
terms, uniformly by their separation from \(t\). The negative
weighted residue gives \(A(t)t^{-k}\), and the leading jump divided
by \(2\pi i\) gives \(D(t)k^{-p}\).

The bounds and continuity of \(A,D\) follow from those of \(B_t\)
and from \(a,a'\ne0\) on the compact arc, after shrinking the
parameter neighborhood if needed. Finally,
\[
 e^{c(w)}
 =\frac{\pi\,a(w)}{\Gamma(p)\sin(\pi u)\,w\,(\beta-i\gamma\cot(\theta/2))}
   \frac{B_w(w)^2}{B_w(1)^2}
 =-\frac{A(w)}{D(w)}.
\]
\end{proof}

\section{The finite inverse corner}\label{sec:corner}

For symbols with absolutely summable coefficients, define on
\(\ell^2(\mathbb Z_{\ge0})\)
\[
 T(h)=(h_{i-j})_{i,j\ge0},\qquad H(h)=(h_{i+j+1})_{i,j\ge0},
 \qquad \widetilde h(z)=h(z^{-1}).
\]
These operators are bounded by the sum of the absolute coefficients.
This follows by zero extension and the shift bound for convolution,
using reflection of the input indices for \(H(h)\). Write \(e_j\)
for the \(j\)-th coordinate vector and \(I_Q\) for the identity on the
range of a projection \(Q\).

\begin{lemma}\label{lem:corner}
Let \(m=n+1\), let \(P\) project onto coordinates \(0,\ldots,n\), and
put \(Q=I-P\) and \(K=H(U)H(\widetilde V)\). For exterior \(t\) in
the parameter neighborhood, if \(I_Q-QKQ\) is invertible on \(Q\),
then \(T_m(f_t)\) is invertible and its inverse corner satisfies
\begin{equation}\label{eq:corner}
 F_n(t):=(T_m(f_t)^{-1})_{n,0}
   =U_n+e_n^*H(U)H(\widetilde V)Q
            (I_Q-QKQ)^{-1}QT(U)e_0 .
\end{equation}
This is the index-one specialization of the B\"ottcher--Widom
inverse-minor formula \cite[Theorem~1.3, Eq.~(3)]{bw2006}.
In this setting \(D_n(a-a(t))=t^n D_m(f_t)F_n(t)\).
\end{lemma}

\begin{proof}
Splitting the intermediate convolution index at zero gives
\(T(gh)=T(g)T(h)+H(g)H(\widetilde h)\). The Hankel product
vanishes if \(g\) has no positive modes or \(h\) has no negative
modes. In particular the upper and lower triangular operators
\(T(f_-)\) and \(T(f_+)\) have inverses given by their reciprocal
symbols, and \(T(f_t)=T(f_-)T(f_+)\). Since \(UV=1\),
\[
 W:=I-K=T(U)T(V)=T(f_-)T(f_t)^{-1}T(f_+),
 \qquad W^{-1}=T(f_+^{-1})T(f_t)T(f_-^{-1}).
\]
Triangularity gives \(PT(f_+^{-1})Q=QT(f_-^{-1})P=0\).
Thus the compression of \(W^{-1}\) to \(P\) is
\(T_m(f_+^{-1})T_m(f_t)T_m(f_-^{-1})\).
Eliminating the \(Q\)-component of \(Wx=y\) for \(y=Py\) gives
\(PW^{-1}P=S^{-1}\) on \(P\), where
\[
 S=PWP-PWQ(QWQ)^{-1}QWP .
\]
The invertibility of \(S\) follows from that of \(W\) and \(QWQ\)
by this elimination. The inverse of \(T_m(f_t)\) is then
\(T_m(f_-^{-1})S T_m(f_+^{-1})\).

The last row of the left triangular factor is \(e_n^*\), since
\(B_t(\infty)=1\). For \(x=T(f_+^{-1})e_0\), we have
\(Wx=T(U)e_0\), using \(T(f_-^{-1})e_0=e_0\). The compressed
right factor applied to \(e_0\) gives \(Px\). Substitution into
\(SPx=PWx-PWQ(QWQ)^{-1}QWx\) yields~\eqref{eq:corner}.
For the cofactor, deleting row \(0\) and column \(n\) of
\(T_m(f_t)\) leaves \(T_n(z^{-1}f_t)\), with sign \((-1)^n\).
Since \(a-a(t)=-t z^{-1}f_t\), the cofactor identity gives the
claimed factor \(t^n\).
\end{proof}

In Kadanoff's notation, Eq.~(8) permits the normalization
\(K^>=-t f_+\), \(K^<=1/f_-\), since \(a-a(t)=K^>/(zK^<)\).
Substituting the leading term of Eq.~(18b) into Eq.~(23)
gives \((1/K^<)_{1-j}\) as the second factor of the
convolution in Eq.~(24) \cite{kadanoff2010}.
With this reciprocal the sum is
\[
 \sum_{j\ge1}(1/K^>)_{n+j-1}(1/K^<)_{1-j}
 =\bigl((1/K^>)(1/K^<)\bigr)_n=-U_n/t .
\]
Using the printed factor \(K^<_{1-j}\) instead gives
\(- (1/f_t)_n/t\). The corrected expression retains the
exterior factor \(B_t^2\) that weights both terms of
Lemma~\ref{lem:coeff}. The following estimate controls the
difference between \(U_n\) and the exact inverse corner when
the two terms cancel.

\begin{lemma}\label{lem:strip}
Fix \(M>0\). Uniformly for \(\arg t\in J\) and
\(\lvert n\log|t|-p\log n\rvert\le M\), as \(n\to\infty\),
\(T_{n+1}(f_t)\) is invertible and \(F_n(t)-U_n=O(n^{2-3p})\).
For the exponents of Lemma~\ref{lem:coeff} this gives
\begin{equation}\label{eq:strip}
 F_n(t)=A(t)t^{-n}+D(t)n^{-p}
               +O(n^{-p-\eta}+n^{2-3p}).
\end{equation}
\end{lemma}

\begin{proof}
Here \(y=|t|^{-2}\) satisfies \(y^n\le e^{2M}n^{-2p}\) and
\(1-y\ge C\log n/n\) for some \(C>0\) and large \(n\).
In particular \(t\) lies in the exterior parameter neighborhood.
With \(\|\cdot\|_{\mathrm{HS}}\) denoting Hilbert--Schmidt norm,
grouping squared entries by \(k=i+j+1\) yields
\begin{align*}
 \|QH(U)\|_{\mathrm{HS}}^2
 &=\sum_{k\ge m+1}(k-m)|U_k|^2\\
 &=O\!\left(n^{2-2p}+\frac{y^{m+1}}{(1-y)^2}\right)
   =O(n^{2-2p}),\\
 \|H(\widetilde V)Q\|_{\mathrm{HS}}^2
 &=\sum_{k\ge m+1}(k-m)|V_{-k}|^2=O(n^{2-2p}),\\
 \|e_n^*H(U)\|^2=\|QT(U)e_0\|^2
 &=\sum_{k\ge n+1}|U_k|^2\\
 &=O\!\left(n^{1-2p}+\frac{y^{n+1}}{1-y}\right)
   =O(n^{1-2p}).
\end{align*}
The algebraic tails follow by integrating \(x^{1-2p}\) and
\(x^{-2p}\), using \(p>1\), and the pole terms sum geometrically.
The operator norm is bounded by the Hilbert--Schmidt norm.
It follows that \(\|QKQ\|=O(n^{2-2p})=o(1)\), so the inverse
on \(Q\) in~\eqref{eq:corner} exists with norm at most \(2\) for
large \(n\). Multiplying the vector bounds with the bound for
\(H(\widetilde V)Q\) gives \(O(n^{2-3p})\) in~\eqref{eq:corner}.
Lemma~\ref{lem:coeff} then gives~\eqref{eq:strip}.
\end{proof}

\section{Root count and proof of Theorem~\ref{thm:bulk}}\label{sec:roots}

Fix \(\delta,\eta\) as in the theorem and choose \(J\) to
contain the angles of the requested indices in its interior.
For \(w=z_j\) write
\begin{equation}\label{eq:disk}
 t_j(s)=w\exp\!\left(\frac{p\log n+c(w)+s}{n}\right).
\end{equation}
For \(|s|\le1\), these points lie strictly inside the strip of
Lemma~\ref{lem:strip} when \(M>1+\sup_{\theta\in J}|\Re c(e^{i\theta})|\).
The matrix entries of \(T_{n+1}(f_t)\) are holomorphic in \(t\)
because \(f_t=-z(a-a(t))/t\). Thus \(F_n(t_j(s))\) is
holomorphic on a neighborhood of this disk for large \(n\).

We have \(n^p t_j(s)^{-n}=e^{-c(w)-s}\) and
\(|t_j(s)-w|=O(\log n/n)\), uniformly on the disk.
Taking an amplitude H\"older exponent \(\xi\) with
\(\eta<\xi<\min(q,1)\) gives a variation
\(O((\log n/n)^\xi)=O(n^{-\eta})\). Since
\(e^{c(w)}=-A(w)/D(w)\) and \(2p-2=2q>\eta\), equation~\eqref{eq:strip}
now gives
\begin{equation}\label{eq:rouche}
 n^p F_n(t_j(s))=D(w)(1-e^{-s})+O(n^{-\eta})
 \qquad (|s|\le1).
\end{equation}
On \(|s|=C n^{-\eta}\), the leading term has modulus at least
\((\inf_{w}|D(w)|)|s|/2\) for large \(n\), by the exponential series.
Choose \(C\) to make this larger than the error bound. Rouch\'e's
theorem gives one zero, counted with multiplicity, in the small
disk. The comparison term also has a uniformly positive lower
bound on \(|s|=1/2\), so there is exactly one zero in that fixed
disk. 

In the coordinate \(\log|t|+i\arg t\), with \(0<\arg t<2\pi\),
the centers of consecutive disks in angular order are separated in
imaginary part by \((2\pi+o(1))/n\), by uniform continuity of \(c\).
The fixed disks have radii \(1/(2n)\) in this coordinate and are
disjoint. The map \(a\) is injective on a sufficiently thin
neighborhood of the compact arc. Otherwise two distinct points
with equal images in shrinking neighborhoods would converge
along a subsequence to points on the arc with equal images.
Injectivity on the circle forces a common limit \(w_0\). In
a small disk about \(w_0\) we have
\(|a'(z)-a'(w_0)|\le |a'(w_0)|/2\), so integration along
segments gives
\(|a(z)-a(y)|\ge |a'(w_0)||z-y|/2\), a contradiction.
The cofactor formula in Lemma~\ref{lem:corner} and nonvanishing of
\(a'(t_j(s))t_j'(s)\) now give distinct eigenvalues
\(a(t_j(s))\), each algebraically simple. Expanding \(a(we^x)\)
at \(x=0\) gives~\eqref{eq:asymptotic}, since the root satisfies
\(|s|\le Cn^{-\eta}\) and the Taylor remainder is
\(O((\log n)^2/n^2)=O(n^{-1-\eta})\) uniformly.

To obtain one labeling for all fixed bulk intervals, choose strictly
increasing thresholds \(N_\ell\ge\ell\) for \(\ell\ge3\) so that the
fixed-disk count and distinctness hold for \(\delta=1/\ell\) whenever
\(n\ge N_\ell\). For a given \(n\), use the largest such \(\ell\)
with \(N_\ell\le n\), assigning unused labels to the remaining
eigenvalues with multiplicity. Use any labeling if there is no such
\(\ell\). For each fixed \(\delta,\eta\), the chosen interval eventually
contains all its indices, and uniqueness in the same fixed disks
identifies the roots with those just estimated. This completes the proof.

\section{The Hessenberg slice and evaluation of the phase}\label{sec:hessenberg}

When \(v=1\), we have \(\beta=\gamma-1\), \(0<\gamma<1/2\),
and \(a(z)=-(1-z)^q/z\). For exterior \(t\) near the bulk arc,
or \(t\) on that arc, \(b_t\) extends holomorphically into the
disk and continuously to its boundary. This follows from
\(b_t(z)=(-(1-z)^q-a(t)z)/(z-t)\), with a removable value at
\(z=t\) when \(t\) lies on the arc. The boundary values are
nonzero with winding zero. Interior circles near the boundary
have the same winding by uniform convergence, so the argument
principle rules out zeros in the disk. A holomorphic logarithm
then has continuous boundary values by local nonvanishing and
has no negative Fourier modes. Hence \(B_t=1\) and
\(H(\widetilde V)=0\). On this slice the phase satisfies
\[
 e^{c(w)}=-\frac{\pi a(w)^2}
               {\Gamma(1+q)\sin(\pi q)\,w^2a'(w)} .
\]
This is the argument of the logarithm in
Bogoya, B\"ottcher, and Grudsky's expansion with power \(q\)
and analytic multiplier \(-1\)
\cite[Theorem~1.3, Eq.~(1.5)]{bbg2012}.
Their remainder is \(O(n^{-1-q})+O(n^{-2}\log^2 n)\) on this
slice. For a comparison using a continuous phase, take the value
with imaginary part \(\pi\) at \(w=-1\) and continue along the
arc, as in~\eqref{eq:phase}. A branch differing by \(2\pi i m\)
shifts the centers by \(m\) lattice spacings in increasing angular
order, up to \(o(1/n)\) from the variation of \(c\).
Thus a pointwise principal branch can be compared by the
corresponding integer relabeling on each arc where the offset
is constant.

For numerical evaluation on a fixed bulk arc, one can sample
\(b_w(e^{i\phi})\) at \(N\) equally spaced angles, using the
removable value if a sample equals \(w\), and unwrap the argument
by successive principal increments. Nonvanishing and uniform
continuity on the arc and circle ensure that, for sufficiently
large \(N\), successive arguments of a continuous logarithm
differ by less than \(\pi\). The winding calculation ensures
closure. The discrete Fourier coefficients of the resulting
logarithm differ from the exact coefficients only by the usual
alias terms. In fact absolute convergence permits termwise
sampling, and for \(1\le k\le K\le N/2\) the error at mode
\(-k\) is bounded by
\(\sum_{\ell\ne0}|(L_w)_{-k+\ell N}|=O(N^{-p})\), uniformly in
\(w\) on the arc. The omitted tail of~\eqref{eq:phase} is
\(O(K^{-q})\). The total phase error is therefore
\(O(K^{-q}+K N^{-p})\). The discrete Fourier transform costs
\(O(N\log N)\) per point if evaluated by a fast Fourier transform,
and the truncated phase sum costs \(O(K)\).

Theorem~\ref{thm:bulk} also quantifies the error caused by omitting
the phase. Let \(J_\delta=[2\pi\delta,2\pi(1-\delta)]\), and let
\(\widehat\lambda_{j,n}=a(z_j)+p z_j a'(z_j)\log(n)/n\).
The theorem and continuity on \(J_\delta\) give
\[
 \lim_{n\to\infty} n\max_{\delta n\le j\le(1-\delta)n}
    |\lambda_{j,n}-\widehat\lambda_{j,n}|
     =\max_{\arg w\in J_\delta,\, |w|=1}|wa'(w)c(w)|.
\]
Indeed the scaled error differs from \(|z_j a'(z_j)c(z_j)|\)
by \(O(n^{-\eta})\) uniformly, and the bulk grid becomes dense
in the arc.

\section{Conclusions}

For fixed Fisher--Hartwig parameters and fixed bulk fractions,
Theorem~\ref{thm:bulk} gives a power-saving error in the location
of each indexed eigenvalue and proves its eventual simplicity.
The \(1/n\) correction incorporates the exterior factor evaluated
at both the spectral parameter and the power singularity. The
uniform additive inverse-corner estimate captures the cancellation
of the pole and branch-cut terms on the scale required to count individual
eigenvalues.

\section*{Data and code availability}
This preprint presents a theoretical mathematical proof; no external empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}